\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A parity obstruction for divisor sums near quadratic values},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ph}{\varphi}
\newcommand{\E}{\mathbb E}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\NN}{\mathbb N}

\newcommand{\cT}{\mathcal T}
\newcommand{\cP}{\mathcal P}
\newcommand{\cI}{\mathcal I}
\newcommand{\cC}{\mathcal C}

\newcommand{\Poi}{\operatorname{Poi}}
\newcommand{\sgn}{\operatorname{sgn}}

\makeatletter
\renewcommand*\l@section{\vskip4.4pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries A parity obstruction for divisor sums\\[3pt]
near quadratic values\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $\cP$ be a fixed integer quadratic with positive leading
coefficient and nonsquare discriminant. We construct a strictly
increasing sequence $m_n$ within $n^{7/10+o(1)}$ of $\cP(n)$
on which the Liouville function has any prescribed mean in
$[-1,1]$. Each large $m_n$ divides a value $\cP(t_n)$. For every
fixed modulus, eventually $t_n\equiv n$ and $m_n\equiv\cP(n)$.

Write $L=\log X$ and $\ell=\log L$. For $X<n\le2X$ the
sequence has the divisor densities of $\cP(n)$ in sums over
$a,c\le X\exp(-2\ell^2)$ with $ac\le X^2\exp(-2L/\ell)$
and arbitrary divisor-bounded coefficients on the two factors.
It also exhibits cancellation of $\lambda(a)\mu(c)$ on
$abc=m_n$ with $a,c>\sqrt{m_n}\,e^{-u}$, uniformly for
$0\le u\le L/\ell^{10}$. Both errors save every fixed power
of $L$. A count of primes in a chosen range has twice the
Poisson intensity in the second test that it has in the
mean of the sign.

To place one integer near each value we prove a maximal
estimate for the Liouville, M\"obius and von Mangoldt functions
on intervals of length $X^{7/10+\eps}$ about $\cP(n)$, averaged
in absolute value over $n$. The proof uses the large value
theorem of Guth and Maynard.
\end{abstract}

\tableofcontents
\clearpage
\section{How far can divisor sums determine the sign?}\label{sec:results}

Let $\lambda$ be the Liouville function, $\mu$ the M\"obius
function, and $f$ either of them. A way to study
$\sum_{n\le X}f(n^2+1)$ is to put the two signs on different
factors. For every positive integer $m$ we have
\begin{equation}\label{eq:basic}
                f(m)=\sum_{abc=m}f(a)\mu(c).
\end{equation}
All factorizations here are ordered. There is a reason to keep
$a$ and $c$ below $\sqrt m$. With $a,c$ fixed one is counting
multiples of $ac$, so that any information on the roots of
$n^2+1$ modulo $ac$ becomes available.

To make this cut one must account for the intersection of two
tails. For $u\ge0$ put
\[
   R_m(u)=\sqrt m\, e^{-u},\qquad
   O_f(m,u)=\sum_{\substack{abc=m\\ a,c>R_m(u)}}f(a)\mu(c).
\]
For example, when $m$ is squarefree and $1\le R_m(u)<m$, each
single tail in \eqref{eq:basic} sums to $f(m)$. Consequently
\begin{equation}\label{eq:split}
  f(m)=O_f(m,u)-
         \sum_{\substack{abc=m\\ a,c\le R_m(u)}}f(a)\mu(c).
\end{equation}
The small square-divisor correction needed in general is given
below. In \cite[Proposition~2.1]{Bands} we obtained cancellation
of $O_f(n^2+1,u)$ for a range of growing $u$. This leaves a
divisor sum with two unrestricted signs. How close to $X^2$
does the modulus $ac$ have to get in estimates for that sum?

Suppose we could treat every pair of coefficients on
$a,c\le X^{1-\delta}$ for each fixed $\delta>0$. Suppose also
that the intersection of the tails gave cancellation for every
$u=(\log X)^\eta$ with $0<\eta<1$ fixed. Even much stronger
versions of both assumptions are consistent with a full bias
in the sign, as properties of a sequence of integers. We
construct one such integer just above each square.
It can even be required to be a sum of two coprime squares
and to agree eventually with $n^2+1$ to every fixed modulus.
We give the construction for a general quadratic.

\subsect{The sequence}
We write $L=\log X$, $\ell=\log L$, with natural logarithms.
Throughout, $\tau$ counts the positive divisors and $\Omega$
counts prime factors with multiplicity, so that
$\lambda(m)=(-1)^{\Omega(m)}$. Fix
\[
  \cP(t)=a_2t^2+a_1t+a_0\in\ZZ[t],\qquad a_2>0,\qquad
                  \mathfrak d=a_1^2-4a_2a_0.
\]
Assume that $\mathfrak d$ is not a square. Implicit
constants may depend on $\cP$. Set $\sigma=-\sgn(\mathfrak d)$
and write
\[
 \rho(k)=\#\{r\bmod k:k\mid \cP(r)\},\qquad
 g_{q,r}(k)=\frac{q}{[q,k]}
  \#\{t\bmod [q,k]:t\equiv r\bmod q,\ k\mid \cP(t)\},
\]
where $[q,k]$ denotes the least common multiple. In particular
$g_{1,0}(k)=\rho(k)/k$. The conditional densities at distinct
primes multiply. Set
\[
      d_{\lambda,q,r}=1,\qquad
      d_{\mu,q,r}=\prod_p(1-g_{q,r}(p^2)),\qquad d_f=d_{f,1,0}.
\]
The product converges. It is zero precisely when a prime
square divides every value in the indicated class.

\begin{thm}\label{th:sequence}
Fix $-1\le\theta\le1$. There is a strictly increasing sequence
of positive integers $m_n$ and there are integers $t_n$
such that for all large $n$
\begin{gather}
 0<\sigma(m_n-\cP(n))\le n^{7/10+o(1)},\qquad
                       m_n\mid\cP(t_n),\label{eq:distance}\\
 t_n\equiv n,\qquad m_n\equiv\cP(n)\pmod q
          \qquad(1\le q\le\tfrac12\log\log n).\label{eq:localclass}
\end{gather}
For $\cP(t)=t^2+1$, every $m_n$ can be taken to be a sum of
two coprime squares.
Write $\cI=\{n\in I\cap\ZZ:n\equiv r\bmod q\}$, where
$I\subset[X,2X]$ is any interval and $1\le q\le\ell/2$.
Uniformly in $I,q,r$, the following properties hold for
$f=\lambda,\mu$ on the same sequence.
\begin{align}
  \sum_{n\in\cI} f(m_n)&=
    \theta d_{f,q,r}\frac{|I|}{q}+o(X/q),\label{eq:bias}\\
  \sum_{n\in\cI}O_f(m_n,u)&\ll_A X L^{-A}
                     \quad(0\le u\le L/\ell^{10}).\label{eq:ov}
\end{align}
Here $|I|$ is real length. Put
\begin{equation}\label{eq:Y}
                  Y=Xe^{-2\ell^2},\qquad Z=X^2e^{-2L/\ell}.
\end{equation}
For $|\alpha_a|\le\tau(a)^h$, $|\beta_c|\le\tau(c)^h$ we have
\begin{equation}\label{eq:two}
 \left|\sum_{n\in\cI}
   \sum_{\substack{a,c\le Y\\ ac\le Z}}\alpha_a\beta_c
  \left(\ind_{ac\mid m_n}D(a,c,m_n)
              -g_{q,r}(ac)D(a,c,\cP(n))\right)\right|
                           \ll_{A,h,j} X L^{-A}.
\end{equation}
The function $D$ is the indicator of at most $j$ simultaneous
comparisons between real powers of the variables multiplied
together, with arbitrary positive constants. For example
one may take $a,c\le\sqrt m\, e^{-u}$ and
$ac\min(a,c)^3>X^2L^{-B}$ in $D(a,c,m)$. All the assertions
hold for every fixed $A,h\ge0$ and integer $j\ge0$. The
coefficients can be complex. They and the comparisons may
depend on the sequence.
\end{thm}

Taking $D=1$ and supporting the second coefficient at $1$
gives a sum of absolute discrepancies over individual divisors
up to $Y$. In the full form of \eqref{eq:two} the coefficients
are separate, with a free factor $b$. There is no estimate
here against a further arbitrary coefficient on $b$.

The choice $\theta=1$ gives $\lambda(m_n)=1$ on a set of
density one. For each $0<|\theta|<1$, both signs have positive
density in every fixed progression and a bias persists. On
the actual quadratic values one has additional information.
In particular positive lower density for each sign, for
$\lambda(\cP(n))$ as in \cite[Theorem~1.1]{Quad} excludes the two extreme
possibilities. Our conclusion concerns deductions from
\eqref{eq:distance}--\eqref{eq:localclass}, \eqref{eq:ov}
and \eqref{eq:two}. In particular the root of $\cP$
modulo $m_n$ is allowed to be far from $n$, even though
it agrees with $n$ on small moduli. Requiring $t_n=n$
would force $m_n=\cP(n)$ for large $n$. The polynomial
Chowla conjecture remains open.

\subsect{Where the bias remains}
When $1\le R_m(u)<m$ the identity \eqref{eq:split}
holds for $f=\mu$ without a squarefreeness restriction. For $f=\lambda$ one must
add to its right side the term
\[
             \sum_{\substack{d^2\mid m\\d^2\ge\sqrt m e^u}}
                                                  \mu(m/d^2).
\]
Indeed, for the tail $a>R_m(u)$ the sum of $\mu(c)$
over $bc=m/a$ is zero unless $a=m$, which is in the tail.
For $f=\mu$ symmetry gives the second tail. For $f=\lambda$
use $\lambda*1=\ind_{\rm squares}$, where $1$ denotes
the constant arithmetic function and $*$ denotes Dirichlet
convolution. Summing the tail $c>R_m(u)$ gives $\lambda(m)$
less the indicated sum.
For the sequence constructed below the correction is
negligible, even in absolute value after summation over $n$.

\begin{cor}\label{cor:corner}
The sequence in Theorem~\ref{th:sequence} may be taken to
satisfy, for $3\ell^2\le u\le L/\ell^{10}$,
\begin{equation}\label{eq:corner}
  \sum_{n\in\cI}\sum_{\substack{abc=m_n\\
              a,c\le R_{m_n}(u)\\ac>Z}} f(a)\mu(c)
             =-\theta d_{f,q,r}\frac{|I|}{q}+o(X/q).
\end{equation}
\end{cor}
In this last range $b\ll e^{2L/\ell}$ and
$a,c\gg X\exp(u-2L/\ell)$. In particular both signs in the
divisor sum can be carried by factors of size $X^{1-o(1)}$.
The corollary will follow at the end of the construction.

\subsect{An estimate on the integers}
To put a single integer in each of the intervals in
\eqref{eq:distance}, we first need to know their masses
under a signed perturbation of a positive weight.
The same argument has the following application independent
of the construction. Write $\Lambda$ for the von Mangoldt
function.

\begin{thm}\label{th:cells}
Here $\cP$ can be any integer quadratic with positive
leading coefficient, including one with square discriminant.
Let $X^{7/10+\eps}\le H\le X$, $\eps>0$, and let $\xi$ be a
Dirichlet character modulo $q\le L^B$. Write $\delta_\xi=1$
if $\xi$ is principal and zero otherwise. For any one of
\[
  b(m)=\lambda(m)\xi(m),\qquad b(m)=\mu(m)\xi(m),\qquad
  b(m)=\Lambda(m)\xi(m)-\delta_\xi,
\]
we have for all fixed $A,B>0$
\begin{equation}\label{eq:cells}
 \sum_{X<n\le2X}\ \sup_{J\subset[-H,H]}
           \left|\sum_{h\in J\cap\ZZ} b(\cP(n)+h)\right|
                       \ll_{\eps,A,B} XH L^{-A}.
\end{equation}
The supremum is over intervals, separately for each $n$.
\end{thm}

Thus for each $n$ outside a set of size $O_D(XL^{-D})$,
with $D$ as large as desired, the error is at most $H L^{-A}$
for all these intervals, for any prescribed $A$. The same
holds for prime counts with weight $\Lambda$ in a reduced
residue class, with main term given by the length divided
by $\ph(q)$. To see this use character orthogonality and
increase the initial saving. The error in \eqref{eq:cells}
is measured on the scale $XH$. It gives no cancellation
for a single specified shift such as $h=1$.

\section{Why two intensities occur}\label{sec:idea}

Here is the calculation behind the example. Take a nonnegative
weight $w$ with the divisor densities $\rho(k)/k$. On integers
of size $X^2$ we will change this weight to
\begin{equation}\label{eq:tilt}
                 w(m)\big(1+\theta\lambda(m)F(m)\big),
                      \qquad |F(m)|\le 1 .
\end{equation}
In the mean of $\lambda$ the second term just contributes
$\theta w(m)F(m)$. In the mean of $O_\lambda$ it contributes
$\theta F(m)$ times
\begin{equation}\label{eq:change}
       w(m)\sum_{\substack{abc=m\\ a,c>R_m(u)}}\mu^2(c)\lambda(b).
\end{equation}
The sign on $b$ will matter. Without it the sum of the
absolute weights can grow with $u$.

\subsect{One prime}
Take $\cP(t)=t^2+1$ and $p\equiv1\bmod4$ with
$p>e^{2u}$. In the first sum
the weight of divisibility by $p$ relative to the total
is $2/p$. In \eqref{eq:change} we have $b<e^{2u}$. The
prime can occur in $a$ or in $c$, each contributing
$2/p$ to first order. The terms of total degree at least
two cost $O(1/p^2)$ in the local series at one. Thus if
we count distinct primes in a range with $\sum 2/p=M$,
the two linear terms predict Poisson means $M$ and $2M$.

The inequality on $b$ was useful, but the overlap also
couples $a$ and $c$. The integral that explains why the
prediction survives is, for $b$ and the real product $m$
fixed,
\begin{equation}\label{eq:loglength}
 \int_{\sqrt m e^{-u}<a<\sqrt m e^u/b}\frac{\dd a}{a}
                                      =(2u-\log b)_+ .
\end{equation}
After removing the local corrections in $a$ and $c$, this
length is independent of them. A reciprocal zeta function
in $b$ then keeps the total bounded. Section~\ref{sec:overlap}
makes this argument with the sharp cutoffs, including
the terms for which a correction takes up most of a long
variable.

\subsect{A bounded function of the count}
Fix a $C^1$ function $\psi_0\colon [0,\infty)\to[0,1]$,
zero up to $1$ and one from $2$ onwards. For $T<V$
let
\begin{equation}\label{eq:marks}
 h(t)=\psi_0(t/T)\psi_0(V/t)\quad(t>0),\quad
 h_p=h(\log p),\quad M=\sum_p\frac{\rho(p)}p h_p.
\end{equation}
We take $T\to\infty$ and $V/T\to\infty$. Independently
mark each distinct prime dividing $m$ with probability
$h_p$. Let $J(m)$ count the marks. We use only deterministic
functions $F(m)=\E B(J(m))$ of $m$ here. Write $\Poi(v)B$
for the mean of $B$ under the Poisson law of mean $v$.
For our general $\cP$, the prime number theorem at
fixed modulus gives
$M=\log(V/T)+O(1)$. For
\begin{equation}\label{eq:B}
   b_0=\lfloor 3M/2\rfloor,\quad
   r_0=\Poi(2M)\ind_{[0,b_0]},\qquad
   B(j)=\frac{\ind_{j\le b_0}-r_0}{1-r_0}
\end{equation}
we have
\begin{equation}\label{eq:expect}
     |B|\le1,\qquad \Poi(2M)B=0,\qquad
                  \Poi(M)B=1+O(e^{-cM})
\end{equation}
for some absolute $c>0$ and all sufficiently large $M$.
Indeed, exponential Markov bounds with parameters
$\log(3/2)$ and $\log(3/4)$ give exponential decay of the
upper tail in the first law of mean $M$ and the lower
tail in the law of mean $2M$. In particular $r_0<1/2$.
Exact centering at $2M$ is useful when several powers of
$L$ will be lost after this step.

\subsect{What else is required}
In the main construction we use
\begin{equation}\label{eq:choices}
 T=L/\ell^9,\qquad V=L/\ell^5,\qquad W=L/\ell.
\end{equation}
In the overlap the marked primes cannot occur in $b$.
In the divisor estimates $b$ can be taken so long compared
to the marked primes that the sign on $b$ gives any fixed
logarithmic saving. For the weighted example alone we
will also allow a much smaller separation between the two
tests in Section~\ref{sec:gap}.

To enforce congruences we prescribe the part of $m$ on the
primes of a small modulus. The prescription depends on the
class of $n$. Sections~\ref{sec:lv} and \ref{sec:intervals}
then prove Theorem~\ref{th:cells} and control the available
mass near each quadratic value. A different estimate is needed to
test divisibility on just the intervals belonging to the
right class of $n$. We select these intervals by Fourier
analysis in an affine function of $\sqrt m$ in
Section~\ref{sec:windows}. Only then do we choose a
single integer near each value.

\subsect{Related questions}
Selberg's parity examples, as described in
\cite[Section~1.7.4]{Sieve}, already preserve ordinary
divisibility estimates with a full bias of the Liouville
sign. Ford \cite{FordAS} constructed examples for the
asymptotic sieve. In Ford and Maynard \cite{FMFifths} the
Type II estimates concern products with coefficients on
both factors of the entire integer. The free factor in
\eqref{eq:two} changes the question. With ordinary Type I and Type II
estimates in certain ranges, Aquila \cite[Theorem~A]{AquH}
gives prime-free examples satisfying an additional
cancellation condition on multiples.

Several recent preprints treat the problem of forcing the
right mass on primes from ordinary divisor estimates and
estimates for sums twisted by $\mu$. See Reichardt
\cite{Rei}, Aquila \cite{Aqu}, Kovacich \cite{Kov} and
H.~Li \cite{HLi}. In particular the use of a range of
prime divisors in \eqref{eq:tilt} has direct antecedents.
Aquila \cite[p.~12]{Aqu} uses a linear weight on such a
range. Kovacich \cite[Theorem~1 and Section~3]{Kov}
uses a Chebyshev polynomial in the count and obtains an
example at every prescribed subpower level for the
M\"obius tests. H.~Li \cite[Theorem~1.3]{HLi} restricts
the number of prime factors of a test divisor. Our signed
test is the intersection of two tails. Its two positions
for one marked prime lead to \eqref{eq:expect}.
For positive laws on small primes in sieve sequences see
Gorodetsky \cite{Goro}.

A related problem asks what finite divisibility tables
can detect on actual quadratic values. Wang
\cite[Theorems~1.3, 1.4 and 1.7]{Wang} constructs special
sets of indices with opposite Liouville signs on $n^2+1$
and identical tables up to a prescribed level. His
Theorem~1.7 also treats congruences and three-coordinate
counts. We require an integer for each index and test
divisibility by \eqref{eq:two}, allowing the value itself
to move by \eqref{eq:distance}. This yields estimates over
all intervals of indices. It does not give equality of
the finite tables on actual values.

The polynomial form of Chowla's conjecture is recorded in
\cite[Conjecture~2, p.~349]{CFMRS}. On signs at polynomial
arguments see Ter\"av\"ainen \cite[Theorem~2.3]{Ter},
and for cancellation on quadratic values selected by divisors
see \cite{Roots}. Browning, Sofos and Ter\"av\"ainen
\cite[Theorem~1.5]{BST} study families of polynomials.
For comparison with \eqref{eq:cells}, Grimmelt, Merikoski,
Pandey and Pascadi \cite[Theorem~1.3]{GMPP} estimate
M\"obius sums over $n$ in absolute value on average over
$h$. See also \cite[Theorem~1.1]{Tr} for variation in the
constant term. Here we average in the opposite order.

\subsect{Why use the quadratic starting points}
For almost all short intervals with unrestricted starting
point see Matom\"aki and Radziwi\l\l\ \cite{MRII}.
Bazzanella \cite[Theorem~1]{Bazz} studies primes in
intervals starting at $n^\alpha$ for fixed $\alpha>1$,
giving explicit ranges for certain $\alpha$. Our estimate
also treats the maximum over subintervals, characters
and the two signs.

To compare with an exceptional set for arbitrary origins,
consider the ordinary prime number theorem in intervals
of length $y^\vartheta$ starting at $y\asymp N$,
$\vartheta<1/2$. A fixed relative error persists, with
half the tolerance, on a length $\gg N^\vartheta/\log N$
by the pointwise bound on $\Lambda$. For square starting
points these neighborhoods are disjoint. Thus an
exceptional measure exponent below $1/2+\vartheta$
would suffice to discard only $o(\sqrt N)$ squares.

At $\vartheta=7/20$, a direct substitution of the bounds
from Tables~1 and 2 of Gafni and Tao \cite[Theorem~1.3]{GT}
does not reach this threshold. In their notation the row
at $\sigma'=7/8$ gives upper bounds $12/7$ and $24/5$
for $A(\sigma')$ and $A^*(\sigma')$. The first exceeds
$1/(1-\vartheta)$. Inserting these upper bounds into the
two expressions in the supremum gives
\[
  \min\left(\frac{13}{20}\frac18\frac{12}{7}+\frac34,\,
            \frac{13}{20}\frac18\frac{24}{5}+\frac12\right)
                  =\frac{249}{280}>\frac{17}{20}.
\]
This strict inequality persists for nearby $\vartheta$.
It concerns the result of that substitution alone and
gives no lower bound for the actual exceptional measure.
Our proof instead uses the position of each quadratic
value in a Dirichlet polynomial at twice the frequency
of the arithmetic sum.

\section{The local weights and the first Poisson law}\label{sec:law}

The sums below are over positive integers. We write $x\asymp y$
for upper and lower bounds by fixed positive multiples and
$e(t)=\exp(2\pi i t)$. All interval estimates allow either
convention at an endpoint. Constants in estimates with
arbitrary logarithmic savings can depend on the requested
saving. The estimates with characters of logarithmic modulus
need not be effective.

\subsect{Matching the density at every prime power}
The root count $\rho$ is multiplicative. Let $\chi$
be the primitive quadratic character of the field
$\mathbb Q(\sqrt{\mathfrak d})$. Call a prime bad if
it divides $D_*=2a_2|\mathfrak d|$. For good primes
$\rho(p^i)=1+\chi(p)$ for every $i\ge1$ by lifting the
simple roots. At bad primes $\rho(p^i)\ll_{\cP}1$.
Indeed
\begin{equation}\label{eq:squareid}
            4a_2\cP(t)=(2a_2t+a_1)^2-\mathfrak d .
\end{equation}
For $i>v_p(\mathfrak d)$, a square root of $\mathfrak d$
modulo $p^i$ requires $v_p(\mathfrak d)$ even. After
division by the fixed power of $p$ there are at most
four roots of a unit and a bounded number of lifts.
Taking preimages under $t\mapsto 2a_2t+a_1$ costs at
most another fixed factor.

Write $w(m)=\prod_p w_p(v_p(m))$, with
\begin{equation}\label{eq:w}
  w_p(i)=\frac{\rho(p^i)-\rho(p^{i+1})/p}{b_p}\quad(i\ge0),
  \qquad
  b_p=\begin{cases}
       1-\rho(p)/p & (p\text{ good}),\\
       1 & (p\text{ bad}).
      \end{cases}
\end{equation}
The entries are nonnegative by counting lifts.
At good primes we have $w_p(0)=1$. For $i>0$ the weight
is $2(p-1)/(p-2)$ at split good primes and zero at
inert good primes. Keeping a separate convention at bad
primes matters. For $\cP(t)=t^2+t+2$ one has $\rho(2)=2$,
so division by $1-\rho(2)/2$ would fail. In our convention
$w_2(0)=0$ in this example. In all cases telescoping gives
\begin{equation}\label{eq:local}
    \sum_{i\ge0} w_p(i)p^{-i}=1/b_p,\qquad
     \frac{\sum_{i\ge j}w_p(i)p^{-i}}
          {\sum_{i\ge0}w_p(i)p^{-i}}=\frac{\rho(p^j)}{p^j}
                    \quad(j\ge0).
\end{equation}
Write
\[
  \mathcal Z(s)=\zeta(s)L(s,\chi),\qquad \alpha=L(1,\chi),
  \qquad R=1*\chi,\qquad U_0=\mu*(\mu\chi).
\]
Here $1$ in a convolution is the constant arithmetic function.
The coefficients of $\mathcal Z$ and $1/\mathcal Z$ are
$R$ and $U_0$. We have $0\le R\le\tau$ and $|U_0|\le R$,
as one sees prime by prime. We will use
\begin{equation}\label{eq:sums}
 \sum_{j\le y}R(j)=\alpha y+O(\sqrt y),\qquad
 \sum_{j\le y}U_0(j)\ll y\exp(-c\sqrt{\log(2y)})\qquad(y\ge1).
\end{equation}
Both follow by the hyperbola method, using the bounded
partial sums of $\chi$ in the first case and the classical
prime number theorem in M\"obius form at fixed modulus in
the second. The latter follows from the classical zero-free
region and Perron's formula for the reciprocal functions.
For instance take $y$ half-integral, $H=\exp(\sqrt{\log y})$
and truncate at $H$ on $1+1/\log y$ for $1/\zeta$ or
$1/L(\cdot,\chi)$. The truncation costs $O(y(\log y)^2/H)$.
Up to height $H$ one can move to $1-c/\log H$ with
polylogarithmic bounds for the reciprocals, taking $c$
small enough for the fixed character.
For the analytic background see \cite[Chapter~5]{IK}.

Extracting $\mathcal Z$ from the series of $w$ leaves a
series absolutely convergent at $3/4$. The linear coefficient
at a good prime $p$ is $O(1/p)$ and all higher
coefficients are bounded. The finitely many other factors
have bounded coefficients.
Thus the residue $C$ of the series of $w$ at one is positive,
and the mean is $C$ by \eqref{eq:sums}. With a factor
$\mu^2$ the residue is $Cd_\mu$ by \eqref{eq:local}.

\subsect{A convention for carrying all the marks}
Work with measures on the nonnegative integers. Write
$\delta_i$ for unit mass at $i$, multiply by convolution
and take the sum of absolute masses as norm. In particular
the unit is $\delta_0$. To keep the law of $J(m)$ in an
Euler product, multiply a positive power of $p$ by
\[
                     H_p=\delta_0+h_p(\delta_1-\delta_0)
\]
once, whatever the power. The linear functional applying
any $B$ of modulus at most one has norm at most one.
We also use the norm of a Dirichlet series at $\sigma$
to mean the sum of its coefficient norms weighted by
$n^{-\sigma}$, with the analogous convention in several
variables. These norms are submultiplicative.

For this section and the next two, allow
\begin{equation}\label{eq:ratios}
    D_0=V/T\longrightarrow\infty,\qquad D_0^2\le T,\qquad
                            V D_0\le L.
\end{equation}
For an interval $I\subset (X^2,2X^2]$ put
\[
 \langle A\rangle_I=\frac{1}{CX^2}\sum_{m\in I}w(m)A(m),
                   \qquad v_I=|I|/X^2.
\]
We use $I$ here for an interval of values $m$. The same
arguments apply in fixed dilates of this range with
constants depending on the dilate.

\begin{lem}\label{lem:first}
For $F(m)=\E B(J(m))$, $|B|\le1$, we have
\begin{equation}\label{eq:firstlaw}
 \langle f\lambda F\rangle_I
       = v_I d_f\,\Poi(M)B+
          O\big(D_0^{C_1}(e^{-cT}+e^{-cL/V}+X^{-c})\big).
\end{equation}
Here and below $c>0$ may decrease and $C_i$ may increase
from one occurrence to the next.
\end{lem}
\begin{proof}
In the series of $w(m)f(m)\lambda(m)$ with the marks,
extract $\mathcal Z$. The correction has norm $O(D_0^{C_1})$
at $1-1/V$. The additional linear terms are $O(h_p)$,
$p^{1/V}\le e$ on their support and
$\sum h_p/p\ll1+\log D_0$. Higher degrees are absolutely
summable uniformly. In the convolution with $R$ we can
discard correction indices $>X^{1/4}$, at normalized
cost $O(D_0^{C_1}e^{-L/(4V)})$, using the upper bound
$\sum_{j\le y}R(j)\ll y$. For smaller indices use
\eqref{eq:sums}. The error saves a power of $X$ and
we can complete the sum of the correction at one.

When $f=\mu$ and $d_\mu=0$, the weight vanishes on
all squarefree integers and the formula holds identically.
Otherwise, at each marked prime, the local factor at one
relative to the unmarked one is
\[
        \delta_0+\frac{\rho(p)h_p}p(\delta_1-\delta_0)
                                   +O_{\|\cdot\|}(h_p/p^2).
\]
Indeed $f(p)\lambda(p)=1$. This differs from the exponential
of the linear term in $1/p$ by $O(h_p/p^2)$ in norm.
That exponential is a probability law. Replacing the
factors one at a time gives $\Poi(M)$ with error
$O(D_0^{C_1}e^{-T})$. The unmarked residue was computed
above.
\end{proof}

\subsect{Multiples}
For later use put
\[
     w_*(k)=\prod_{\substack{p^i\Vert k\\p\text{ good}}}
                                w_p(i)(1+C_2 p^{-3/4})
\]
with $C_2$ a sufficiently large constant. If
$w_*(k)=0$ every multiple has weight zero. Otherwise the
series in $j$ of $w(kj)$, after extracting $\mathcal Z$,
has correction of norm $\ll w_*(k)$ at $3/4$. The local
corrections at bad primes have bounded norms uniformly
in $v_p(k)$. At each good prime $p\mid k$ divide the
entire local series by $w_p(v_p(k))$. The
constant is one and all coefficients have modulus at
most one before extraction. No reciprocal of a local
factor of $w$ is needed. By \eqref{eq:local} the residue
is $C\rho(k)$, since the local tail starting at $p^i$
is multiplied by $p^i$. It follows that
\begin{equation}\label{eq:positive}
     \sum_{j\le y}w(kj)=C\rho(k)y+O(w_*(k)y^{3/4}).
\end{equation}
Also $w_*(ab)\le w_*(a)w_*(b)$ and
$\sum_{j\le y}w_*(j)\ll y$, by extracting $\mathcal Z$
once more. In particular the harmonic sum of $w_*$
in any unit interval of logarithms is bounded.

With $f(j)$ inserted in \eqref{eq:positive}, extract
$1/\mathcal Z$ and use the same norm bound. Truncating
the correction at $\sqrt y$ and applying \eqref{eq:sums}
gives
\begin{equation}\label{eq:neg}
      \sum_{j\le y}w(kj)f(j)\ll
                   w_*(k)y\exp(-c\sqrt{\log(2y)}).
\end{equation}
Thus $\langle f\rangle_I\ll_A L^{-A}$. The same holds for
$\langle O_f(\cdot,u)\rangle_I$ for $0\le2u\le T$.
Indeed fix $k=bc$ and sum on the interval for $a$, whose
lower bound is $X e^{-u}=X^{1-o(1)}$. The harmonic sum over
$b,c$ with majorant $w_*(bc)$ costs $O(L^2)$.

\section{The Poisson law inside the overlap}\label{sec:overlap}

In the following computation $F,B$ are still arbitrary
as in Lemma~\ref{lem:first}. We will specialize to
\eqref{eq:B} only after taking out the full Poisson law.

\begin{prop}\label{prop:second}
There is a bounded function $K_f$ on $[0,\infty)$,
with $K_f(u)=d_f+O_A((1+u)^{-A})$ for each fixed $A>0$,
such that for $0\le 2u\le T$
\begin{align}
  \langle O_f(\cdot,u)\lambda F\rangle_I
   ={}&v_I K_f(u)\,\Poi(2M)B \notag\\
      &+O\big(D_0^{C_1}(e^{-cT}+e^{-cL/V}+X^{-c})\big). \label{eq:second}
\end{align}
\end{prop}

The rate in the limit of $K_f$ need not be used to cancel
the overlap. With \eqref{eq:B} the whole main term in
\eqref{eq:second} vanishes even at bounded $u$.

\subsect{Three variables}
In order $a,c,b$ the coefficients after the twist by
$\lambda(m)$ are
\[
          w(acb)\, f(a)\lambda(a)\mu^2(c)\lambda(b).
\]
Since $b<e^{2u}$, we may put the marks on $ac$ alone,
once per prime, and use that convention on extending
the series to all $b$. Extract
\[
                 \frac{\mathcal Z(s_a)\mathcal Z(s_c)}
                      {\mathcal Z(s_b)}.
\]
Let $G_H(l_1,l_2,l_3)$ denote the coefficients left over,
and $G_0$ those without marks. Writing $l=l_1l_2l_3$, we get
\begin{equation}\label{eq:triple}
 \sum_{l_1,l_2,l_3}
    \frac{\norm{G_H(l_1,l_2,l_3)}}{(l_1l_2)^{1-1/V}l_3^{3/4}}
                        \ll D_0^{C_1}.
\end{equation}
At good primes the three linear coefficients match up to $O(1/p)$
except for terms $O(h_p)$ in the first two positions.
At all primes the sum of the norms at total local degree $j$ is
polynomial in $j+1$, so all terms of degree at least
two are covered by absolute convergence.

\subsect{A bound uniform in the three correction indices}
Put $a=l_1 r$, $c=l_2 s$, $b=l_3 j$. We claim that
\begin{equation}\label{eq:triplebound}
    \left|\sum_{\substack{acb\in I\\a,c>R_{acb}(u)}}
                  R(r)R(s)U_0(j)\right|\ll X^2/l ,
\end{equation}
where the sum is over $r,s,j$. The uniformity in $u$ matters
if $L/V$ tends to infinity very slowly.

On $r\ge s$, replace the sum in $r$ by $\alpha\,\dd r$
over the indicated interval. If $Y_1=X^2/(lsj)$, this
costs $O(\sqrt{Y_1})$ when $Y_1\ge s/2$, and zero otherwise.
On division by $X^2/l$ the cost is at most a constant times
\[
  \sum_s\frac{R(s)}s
        \sum_{j:\, Y_1\ge s/2}\frac{|U_0(j)|}{j\sqrt{Y_1}}
           \ll\sum_s\frac{R(s)}{s^{3/2}}\ll1.
\]
This follows by summing in dyadic ranges of $Y_1$ using
$|U_0|\le R$. In the integral change variables from $r$
to the product $m$. For each $m$ the remaining sum in
$s$, with weight $R(s)/s$, runs over
\[
      \frac{\sqrt m\,e^{-u}}{l_2}<s\le
        \min\left(\sqrt{\frac{m}{lj}},
                   \frac{\sqrt m\,e^u}{l_2 l_3 j}\right),
\]
with a possible strict upper endpoint. Call this sum $A_m(j)$.
It decreases with $j$ and its variation on any unit
interval of $\log j$ is bounded, since the upper endpoint
changes by at most a factor $e$ there. By \eqref{eq:sums},
the tails of $\sum_j U_0(j)/j$ starting at $j_0$ are
$O_A((1+\log j_0)^{-A})$, and the full sum is zero.
Indeed if $E(j)=\sum_{k\ge j}U_0(k)/k$, then
\[
 \sum_j\frac{U_0(j)}{j} A_m(j)
     = \sum_{j\ge2}E(j)\big(A_m(j)-A_m(j-1)\big)\ll 1.
\]
There is no term involving $E(1)A_m(1)$ since $E(1)=0$.
The bound follows by summing the variations just obtained.
Integrating $\alpha\,\dd m/l$ proves the claim on this
half. Interchanging $r$ and $s$ gives the other half.

\subsect{The length and the free variable}
By \eqref{eq:triple} and \eqref{eq:triplebound} we may
discard $l_1l_2>X^{1/4}$ at normalized cost
$O(D_0^{C_1} e^{-L/(4V)})$. Otherwise
$r,s\gg X^{3/4} e^{-u}$, and replacing both their counts
by $\alpha$ times length saves a power of $X$.
For each replacement the scale of the variable in
\eqref{eq:sums} is at least $X^{3/4}e^{-u}/2$ whenever
the interval is nonempty. The other weights in absolute
harmonic sums cost at most powers of $L$, by
\eqref{eq:triple} and $|U_0|\le R$.

For fixed $j$, the change to $a,m$ has area element
$\dd a\,\dd m/(alj)$. Thus \eqref{eq:loglength} brings in
\[
            Q_0(t)=\sum_{j\ge1}\frac{U_0(j)}{j}(t-\log j)_+ .
\]
This function is bounded on the line. For $t\ge0$ it
equals $\alpha^{-1}+O_A((1+t)^{-A})$ by \eqref{eq:sums}.
Indeed the harmonic sums with additional weights
$1,\log j$ have values $0,-1/\alpha$ by the value and
derivative of $1/\mathcal Z$ at one. Before applying $B$,
our main term is therefore the measure
\begin{equation}\label{eq:exactmeasure}
       v_I\,\frac{\alpha^2}{C}\sum_{l_1,l_2,l_3}
          \frac{G_H(l_1,l_2,l_3)}{l} Q_0(2u-\log l_3),
\end{equation}
where the large corrections have been restored using
the boundedness of $Q_0$.

\subsect{Removing the marks}
Sum the first two indices of the correction with harmonic
weights. Keep the third as a Dirichlet series with norm
at one. At each prime the resulting marked factor differs
from the unmarked factor multiplied by
\[
              \exp\left(\frac{2\rho(p)h_p}p
                                  (\delta_1-\delta_0)\right)
\]
by $O(h_p/p^2)$ in this norm. To see the coefficient $2$,
the two linear terms from $a$ and $c$ each contribute
$w_p(1)h_p(\delta_1-\delta_0)/p$, and the term from $b$
is unchanged. All mixed terms involving the third place
and a mark have degree at least two. The norms of the
partial products are $O(D_0^{C_1})$. Replacing one prime
at a time in \eqref{eq:exactmeasure} now extracts the
law $\Poi(2M)$ at cost $O(D_0^{C_1}e^{-T})$.

Define $K_f(u)$ by \eqref{eq:exactmeasure} with $G_0$
in place of $G_H$ and without $v_I$. The estimate for
$Q_0$ and the convergence at $3/4$ in the third place
give, by separating $l_3>e^u$,
\[
   K_f(u)=\frac{\alpha}{C}\sum_{l_1,l_2,l_3}
                       \frac{G_0(l_1,l_2,l_3)}{l}
                      +O_A((1+u)^{-A}).
\]
The constant is $d_f$. On the diagonal $s_a=s_c=s_b$,
\eqref{eq:basic} makes the coefficients before extraction
equal to $w(m)f(m)\lambda(m)$, and the factor extracted
is $\mathcal Z$. This proves Proposition~\ref{prop:second}.

\section{Weighted examples for slowly separating cutoffs}\label{sec:gap}

Before choosing individual integers we can measure the
separation needed to make the two estimates coexist in a
weighted example. Here there is no prescribed rate of
divergence. The absolute value can be taken separately
for every pair of divisors. This section can be read
independently of the localization near quadratic values.

\begin{thm}\label{th:gap}
Let $0\le U$, $1<W\le L$ and $W/(1+2U)\to\infty$.
Put
\[
      D_0=(W/(1+2U))^{1/4},\quad T=W/D_0^2,\quad V=W/D_0.
\]
Use \eqref{eq:marks} and \eqref{eq:B} and set
\[
      A_m=\frac{w(m)}{CX}\big(1+\theta\lambda(m)F(m)\big)
                   \qquad (X^2<m\le2X^2).
\]
For every fixed $A>0$ these nonnegative weights satisfy
\begin{align}
  \sum_{m\in I} A_m&=|I|/X+O_A(XD_0^{-A}),\notag\\
  \sum_{m\in I} A_m f(m)&=\theta d_f |I|/X+o(X),\notag\\
  \sum_{m\in I} A_m O_f(m,u)&\ll_A XD_0^{-A}
                                      \qquad(0\le u\le U),\notag\\
  \sum_{\substack{a,c\le 2X\\ac\le X^2e^{-W}}}
      \sup_I\left|\sum_{\substack{m\in I\\ac\mid m}} A_m
                  -\frac{|I|}{X}\frac{\rho(ac)}{ac}\right|
                              &\ll X\exp(-c_0\sqrt{D_0}),\label{eq:gap}
\end{align}
uniformly for intervals $I\subset (X^2,2X^2]$, with $c_0>0$.
\end{thm}

For instance one can take $U=L^\eta$, $W=L^\eta\log\ell$
for fixed $0<\eta<1$. The last bound is then $o(X)$.

For comparison suppose $U\to\infty$, $U=o(L)$ and
$W=O(U)$. By \cite[Theorem~1.3]{Rigidity}, the left side of
\eqref{eq:gap} being $o(X)$ forces
\[
  \int_0^1\omega(s)\sum_m A_m O_f(m,sU)\dd s
                       =\sum_m A_m f(m)+o(X)
\]
for each smooth probability density $\omega$ supported
in $(0,1)$ and any nonnegative weights on $(X^2,2X^2]$.
Indeed, divide the weights by $X$, take the full interval
and restrict both divisors to $a,c\le X$. Thus a nonzero
limiting Liouville mean is incompatible with uniform
$o(X)$ overlap in that range. This comparison uses
only the positive direction of the companion paper.
The construction below is independent of it.

Simply truncating all correction factors at a fixed power
of the shortest free variable would leave logarithmic losses.
We will use the smooth marking in \eqref{eq:marks} and one
zero integral to avoid them.

\begin{proof}
The parameters satisfy \eqref{eq:ratios} and $2U<T$.
The two signed sums follow from \eqref{eq:expect},
Lemma~\ref{lem:first}, Proposition~\ref{prop:second}
and \eqref{eq:neg}. The total mass follows from the
multiple estimate below with $k=1$.

Let $\sigma$ be the positive measure with mass
$\rho(p)h_p/p$ at $\log p$ for each prime. Define
\[
      Q_1(t)=e^{-t}\sum_{j\le e^t}U_0(j).
\]
It vanishes for $t<0$, is $O(\exp(-c\sqrt t))$ for
$t\ge0$, and has integral zero. Indeed its integral on
$[0,y]$ is $\sum_{j\le e^y}U_0(j)/j-Q_1(y)$. By
$|U_0|\le R$ its total variation there is $O(1+y)$.
We claim that, with additive convolution on the real line,
\begin{equation}\label{eq:zero}
        |Q_1*\sigma(t)|\ll T^{-2}\exp(-c\sqrt{t/V})\qquad(t\ge0).
\end{equation}
For $0\le t\le 2V$ replace $\sigma$ by $h(v)\dd v/v$.
On each subinterval of $[T,V]$ the error in mass is
$O(e^{-c\sqrt T})$ by the prime number theorem modulo
the conductor of $\chi$ and partial summation. The bounded variation of $h$
is uniform, and testing against $Q_1(t-v)$ costs $O(1+V)$.
This suffices since $V\le T^{3/2}$. The function
$b_1(v)=h(v)/v$, extended by zero, has Lipschitz constant
$O(T^{-2})$. Hence
\[
    \left|\int Q_1(y)(b_1(t-y)-b_1(t))\,\dd y\right|
                 \ll T^{-2}\int_0^\infty y |Q_1(y)|\,\dd y
                 \ll T^{-2}.
\]
For $t>2V$ the exponential bound for $Q_1$ suffices
directly. This proves \eqref{eq:zero}.

Keep the law of the count as in Section~\ref{sec:law}.
In the series in $j$ of $w(kj)\lambda(j)$ with marks
on $kj$, extract
\begin{equation}\label{eq:extra}
       \frac1{\mathcal Z(s)}
       \exp\left((\delta_0-\delta_1)
                           \sum_p\frac{\rho(p)h_p}{p^s}\right).
\end{equation}
The correction coefficients $g_k(d)$ satisfy
$\sum_d\norm{g_k(d)}d^{-3/4}\ll w_*(k)$, increasing
$C_2$ if necessary. At good $p\nmid k$ the extracted linear
coefficient is $-\rho(p)H_p$ and the original one is
$-w_p(1)H_p$. At good $p\mid k$ the mark is already present
in the constant term. After taking out the scalar
$w_p(v_p(k))$ the cost in positive degrees is
$O(p^{-3/4})$ at $3/4$. Bad primes cost a bounded
factor, as in \eqref{eq:positive}.

Dividing a sum up to $e^t$ by $e^t$ turns the first
factor of \eqref{eq:extra} into $Q_1(t)$. A further
factor with coefficients $a_j$ acts by convolution
with the masses $a_j/j$ at $\log j$. Thus the term of
degree $r$ in the exponential acts by
$(\delta_0-\delta_1)^{*r}\sigma^{*r}/r!$, using the two
convolutions in the count and in the logarithm.
For $r\ge1$ put the first copy of $\sigma$ together with
$Q_1$. With the submultiplicative weight
$\exp(c\sqrt{v/V})$ on the positive half-line,
\eqref{eq:zero} bounds their weighted supremum by
$O(T^{-2})$. Each remaining copy of $\sigma$ has weighted
mass $O(1+\log D_0)$ and the correction has weighted
norm $O(w_*(k))$, since $\exp(c\sqrt{v/V})\ll e^{v/4}$.
Summing the exponential costs $D_0^{O(1)}$. In degree zero
we can instead use the stronger weight $\exp(c\sqrt v)$
on $Q_1$ and the correction alone.

Now apply $B$, restore $\lambda(k)$ and take both
endpoints of $I$. Together with \eqref{eq:positive}
this gives, for $t_k=\log(X^2/k)\ge W$,
\begin{equation}\label{eq:each}
 \sup_I\left|\sum_{\substack{m\in I\\ k\mid m}} A_m-
                 \frac{|I|}X\frac{\rho(k)}k\right|
 \ll \frac{X w_*(k)}k D_0^{C_3} T^{-2}
                              \exp(-c\sqrt{t_k/V}).
\end{equation}
The term in degree zero satisfies the same estimate
since $t_k\ge W\ge T$. The assertion on total mass follows.

For $j\le t_{ac}<j+1$ and $a,c\le 2X$ the two nonnegative
numbers $\log(2X/a),\log(2X/c)$ have sum $j+O(1)$.
There are $O(1+j)$ unit squares to sum over. In each of
them the harmonic sum of $w_*(ac)$ is bounded. Consequently
the sum in \eqref{eq:gap} is
\[
  \ll XD_0^{C_3}T^{-2}\sum_{j\ge W-1}
         (1+j)\exp(-c\sqrt{j/V})
  \ll XD_0^{C_3}(V/T)^2\exp(-c'\sqrt{W/V}).
\]
Use $V/T=W/V=D_0$ and decrease the constant in the
exponential.
\end{proof}

\section{Conditioning on the index modulo a small integer}\label{sec:classes}

Return to \eqref{eq:choices} and put $N=a_2 X^2$.
Introduce
\begin{equation}\label{eq:z}
 z(m)=\sqrt{m/a_2}-a_1/(2a_2),\qquad z'(m)=\frac1{2\sqrt{a_2 m}}.
\end{equation}
The point with $z(m)=n$ is at
$m=\cP(n)+\mathfrak d/(4a_2)$, a bounded distance from
the desired value. We give $m$ weight proportional to
$z'(m)$ and make the remaining factor have mean one.
For each fixed $r\bmod Q$ the weight will be defined
on all cells. We will restrict to the cells with index
$r\bmod Q$ only in Section~\ref{sec:windows}.

\subsect{The part supported on the primes of $Q$}
Let $q_\chi$ be the conductor of $\chi$.
Take $D_*q_\chi\mid Q$, $Q\le L^3$. For an integer $m$ write
$m_Q=\prod_{p\mid Q}p^{v_p(m)}$. Let $\pi_r(d)$ be the
probability that $\cP(n)_Q=d$ given $n\equiv r\bmod Q$.
Each probability is the density on a finite period.
The limiting probability of an infinite valuation is
zero by the bound on $\rho(p^j)$, so the probabilities
sum to one. For each fixed $h\ge0$,
\begin{equation}\label{eq:pi}
 d\pi_r(d)\le Q\rho(d),\qquad
       \sum_d\pi_r(d)\tau(d)^h d^{1/2}\ll_h Q^{O_h(1)} .
\end{equation}
Indeed, the first inequality follows by ignoring the
class after paying $Q$. For the second, sum its upper
bound over integers supported on primes dividing $Q$.
Each local sum is bounded in terms of $h$ only.

Let $v=\cP(r)$, $g=(v,Q)$ and $q_0=Q/g$. For each $d$
of positive probability $(d,Q)=g$. Writing $m=dy$,
$(y,Q)=1$, we require
\[
          y\equiv b_d:= (v/g)(d/g)^{-1}\pmod{q_0}.
\]
This is a reduced class, and $q_\chi\mid q_0$.
Indeed $v_p(\cP(r))\le v_p(\mathfrak d)$ at every prime
of $q_\chi$. To see this, write $\mathfrak d=d_* h^2$
with $d_*$ squarefree and signed. At $p\mid d_*$ the
valuation of $\mathfrak d$ is odd, so \eqref{eq:squareid}
gives the bound. The only other possibility is $p=2$
and $d_*\equiv3\bmod4$, where a greater valuation would
give an odd square congruent to $3\bmod4$ after dividing
\eqref{eq:squareid} by $2^{v_2(\mathfrak d)}$.

Choose a large $n\equiv r\bmod Q$ realizing $d$.
Every prime of $\cP(n)/d$ is good and split. Hence
$\chi(b_d)=1$. Set
\[
  w_Q(y)=\ind_{(y,Q)=1}\prod_{p\nmid Q} w_p(v_p(y)),\quad
  C_Q=C\prod_{p\mid Q}\left(\sum_{i\ge0}w_p(i)p^{-i}\right)^{-1}.
\]
This is the positive residue of the series for $w_Q$ and
$C_Q^{-1}\ll Q^{O(1)}$. Our new weight, zero if $\pi_r(d)=0$,
is
\begin{equation}\label{eq:classweight}
  W_r(m)= d\pi_r(d)\frac{\ph(q_0)}{2C_Q}
                   w_Q(y)\ind_{y\equiv b_d\bmod q_0},\quad d=m_Q.
\end{equation}
The factor $2$ accounts for two equal terms in character
orthogonality. On the support of $w_Q$, both the principal
character and the one induced by $\chi$ are identically
one. Both also have value one on $b_d$.

In particular $W_r(m)>0$ implies $m\equiv \cP(r)\bmod Q$.
It also implies the existence of $t\equiv r\bmod Q$
with $m\mid\cP(t)$. The chosen $n$ supplies this condition
at $d$. Every prime of $y$ is good and split, so $\cP$
has a root modulo $y$. Combine the two conditions by
the Chinese remainder theorem, using $(y,dQ)=1$.

Write
\[
   A_r(m)=z'(m)W_r(m)
                            (1+\theta\lambda(m)F(m)).
\]
For an interval $I\subset [X/2,3X]$ we will need the
following global estimates. We allow this larger interval
to accommodate smooth cutoffs later.

\begin{prop}\label{prop:classes}
For every fixed $A,h\ge0$,
\begin{align}
 \sum_{k\le Ne^{-W/2}}\tau(k)^h \sup_I
  \left|\sum_{\substack{z(m)\in I\\ k\mid m}} A_r(m)
                      -|I|g_{Q,r}(k)\right|
           &\ll_{h,A} X L^{-A},\label{eq:classdiv}\\
 \sum_{z(m)\in I} A_r(m)O_f(m,u)
           &\ll_A X L^{-A}\qquad(0\le 2u\le T),\label{eq:classover}\\
 \sum_{z(m)\in I} A_r(m)f(m)
           &=\theta |I|d_{f,Q,r}\,\Poi(M)B+
                                        O_A(X L^{-A}).\label{eq:classsign}
\end{align}
All three estimates are uniform in $r,Q$.
\end{prop}

\subsect{Sums at a prescribed multiple}
We first omit $z'(m)$ and work on any interval
of $m$ in $[N/8,12N]$. We will obtain the same estimates
with $X$ on the right of the error bounds replaced by $N$
and the main terms given by length in $m$. Partial
summation then gives the proposition.

Write $k=k_Q k'$. Keep $k_Q\mid d$, and put $y=k'j$.
For any character $\xi$ modulo $q_0$ the two basic
coefficient sequences on $j$ are
\[
          R_\xi=\xi*(\chi\xi),\qquad
          U_\xi=(\mu\xi)*(\mu\chi\xi).
\]
If $\xi$ is neither of the distinguished characters,
then $\sum_{j\le z}R_\xi(j)\ll Q\sqrt z$ by the hyperbola
method. For every $\xi$, and $e^{W/10}\le z\le 12N$, we have
\begin{equation}\label{eq:sw}
           \sum_{j\le z}U_\xi(j)\ll_A zL^{-A}.
\end{equation}
Apply Siegel--Walfisz in M\"obius form to each long
sum in the hyperbola method. For instance
\cite[Lemma~3.9(ii)]{MSTT} with exponent one and partial
summation on dyadic blocks suffice, since
$Q\le L^3\le(\log z)^{4}$ for large $X$.

To prove \eqref{eq:classdiv}, expand the class in
\eqref{eq:classweight}. In the part without a sign, for
either distinguished character \eqref{eq:positive} gives
residue $C_Q\rho(k')$ in $j$, with a loss of at most
$Q^{O(1)}$ on the error. This follows by omitting the
Euler factors at $Q$, since $(k',Q)=1$. After division
by the scale $dk'$ and multiplication by the normalizing
factors, summing over $d$ gives the density
\[
     \frac{\rho(k')}{k'}\sum_{k_Q\mid d}\pi_r(d)=g_{Q,r}(k).
\]
This equality follows by independence outside $Q$.
For every other character the $R_\xi$ bound just given
replaces the main term by zero. Its correction is the
one in \eqref{eq:positive}, with primes of $Q$ excluded
and with the character twist.

In the signed part of $A_r$, extract $U_\xi$ in $j$
and keep the law of the marks in the correction.
No prime of $Q$ is marked. As in Lemma~\ref{lem:first}
the norm of the correction at $1-1/V$ is
$\ll L^{C_4}w_*(k')$. At primes of $k'$ the possible
mark is put on the constant term as in \eqref{eq:extra}.
First discard $d>e^{W/10}$. By \eqref{eq:pi} and
\eqref{eq:positive} their cost at fixed $k'$ is
$\ll N L^{C_5}w_*(k')e^{-W/20}/k'$,
even with divisor weights on divisors of $d$, increasing
$C_5$ according to the weights. Indeed one can use
the simple bound $\sum_{j\le z}w_Q(k'j)\ll Q^{O(1)}w_*(k')z$
from the same extraction as in \eqref{eq:positive}.
On the rest, $N/(dk')\ge e^{2W/5}$.
Truncate the correction at the square root of this
scale. Its tail saves $\exp(-c W/V)$ and
\eqref{eq:sw} applies on the initial part. The
positive term errors can be treated with the same
cut. Summing over $k_Q\mid d$ costs at most
$\tau(d)^{h+1}$ since each divisor contributes at most
$\tau(d)^h$. This loss is allowed by \eqref{eq:pi}, and
$\sum_{k'\le N}\tau(k')^h w_*(k')/k'\ll_h L^{O_h(1)}$.
This proves \eqref{eq:classdiv} since $W/V=\ell^4$.

\subsect{One sign and the overlap}
Here is a description of the corrections which also gives
the bounds on their coefficients needed for short intervals.
In a product of up to three variables, separate out the
parts on primes of $Q$ in every variable. If their
product is $d$, the coefficient from \eqref{eq:classweight}
after expanding the residue condition is bounded by
$O(d\pi_r(d)/C_Q)$ for each character. Thus one may
sum the corrections on these primes absolutely, even
with fixed divisor powers on the indices, by
\eqref{eq:pi}. Outside $Q$ the series is the same as
before, twisted by $\xi$ on the product. The coefficients
to extract in each variable are $R_\xi$ for a positive
linear term and $U_\xi$ for a negative one. The local
inverse factors used in this extraction at primes of
$Q$ cost $Q^{O(1)}$ in norm at $3/4$.
These operations are identities of coefficients, so
they still hold with restrictions on the indices before
the extraction.

For the part of \eqref{eq:classover} without $\lambda F$,
the long variable $a$ has coefficients $U_\xi$. For the
part with $\lambda F$ it has coefficients $R_\xi$. If
$\xi$ is not distinguished, both give any logarithmic
saving. For instance one can cut the product of the
correction indices at $X^{1/4}$, losing
$O(L^{C_6} e^{-cL/V})$ relative to $N$. Sum in the
remaining variable from $a$ on its interval, of scale
at least $X^{3/4} e^{-u}/2$. The other two variables
cost at most powers of $L$ in absolute harmonic sums.
The same reasoning applies to a single sign.

For a distinguished character we may omit the character
on $y$. In the overlap without $\lambda F$ we still have
\eqref{eq:sw}. In the twisted overlap the calculation of
\eqref{eq:exactmeasure} applies with the modified correction
at primes of $Q$. The marked primes are disjoint from
these. Thus $\Poi(2M)$ is still extracted, and its
contribution is exactly zero after applying $B$.
The errors before the limit of $K_f$ are bounded relative
to $N$ by
\[
              L^{C_7}(e^{-cT}+e^{-c L/V}+X^{-c}).
\]
For the single sign $f(m)$, the part with $\lambda F$
has an extra factor $1$ or $\mu^2(m)$ before the marks.
The first law extracts $\Poi(M)$ as in Lemma~\ref{lem:first}.
For $\mu^2$ the factor from primes of $Q$ is
$\sum_d\pi_r(d)\mu^2(d)$ and the remaining factor is the
product of $1-\rho(p^2)/p^2$ over $p\nmid Q$. Their
product is precisely $d_{\mu,Q,r}$. This proves
\eqref{eq:classover} and \eqref{eq:classsign}.

\section{Large values at twice the frequency}\label{sec:lv}

Take absolute values separately near each $\cP(n)$. By duality
this introduces an arbitrary coefficient $\gamma_n$ of modulus
at most one. Analysis on the logarithmic scale then puts a
factor $(2a_2n+a_1)^{2it}$ next to the ordinary Dirichlet polynomials.
We give the estimate before deriving the cell formula.

Let $0<\delta<1/10$ and
\[
           \cT=X^{13/10-\delta},\qquad s=\frac{\log X}{\log\cT}
                                     >\frac{10}{13}.
\]
Write
\[
    G(t)=X^{-1}\sum_{n\asymp X} \gamma_n n^{2it},\qquad
    P_j(t)=\sum_{l\asymp M_j} b_{j,l}\,l^{-1-it}.
\]
The support of $G$ is in a fixed dilate of $[X,2X]$,
or a bounded union of such dilates. The coefficients
$b_{j,l}$ are Dirichlet characters of moduli at most $L^B$
on intervals in $[M_j,2M_j]$, possibly multiplied by
$\log l$ or by $\mu(l)$. In the latter case we require
$M_j\ll X^{1/2}$.

\begin{prop}\label{prop:lv}
Fix $A,B>0$ and $J\ge1$. There is $\eta>0$ depending
on $\delta,J$ such that if
\[
                 X^{2-\eta}\ll\prod_{j=1}^J M_j\ll X^2,
\]
then for $C$ sufficiently large in terms of $A,B,\delta,J$
\begin{equation}\label{eq:lv}
       \int_{L^C\le |t|\le\cT}
              |G(t)|\prod_{j=1}^J |P_j(t)|\,\dd t\ll L^{-A}.
\end{equation}
\end{prop}

We use the method of Matom\"aki, Pandey, Pliego,
Ter\"av\"ainen and Wang \cite[Section~3]{MPPTW}.
See also R.~Li \cite[Section~2]{RLi} for trilinear sums.
One can estimate the large values of each factor separately.
This allows the factor at $2t$ to contribute to the saving
without multiplying its indices as squares into those of
another polynomial.

\subsect{Two bounds in terms of the size of a set}
Suppose an ordinary Dirichlet polynomial $P$ of length
$M=\cT^m$, with divisor-bounded coefficients before division
by the index, has modulus at least $\cT^{-v}$ on a set
of measure $\cT^e$ in $[-2\cT,2\cT]$. Here $m$ stays
in a fixed compact subset of $(0,\infty)$ and $0\le e\le1$,
allowing an error $O(1/\log\cT)$ at the upper end.
By extracting points separated by at least one, the mean
value theorem and the large value estimate of Guth and
Maynard \cite[Theorem~1.1]{GM} give
\begin{equation}\label{eq:Phi}
                 v\ge \Phi(m,e)-o(1),
\end{equation}
where
\[
 \Phi(m,e)=\min\left(\frac e2,
   \max\left(0,\frac{e-1+m}2,\min\left(\frac{e-1+8m/5}4,
                                      \frac{e+2m/5}4\right)\right)\right).
\]
Indeed, for the number of such points Guth and Maynard
give three terms of exponents $2v,4v-2m/5,1+4v-8m/5$.
The mean value bound gives $2v$ and $1+2v-m$.
The divisor bounds cost $\cT^{o(1)}$. These estimates
apply to $G$ as well after dilating the frequency.
For any fixed positive integer $k$ one may also use
$kv\ge\Phi(km,e)-o(1)$ by applying the bounds to $P^k$,
splitting into a bounded number of dyades.

For $G$, $m=s\ge 10/13$. Thus
\begin{equation}\label{eq:one-third}
                         v_G\ge e/3-o(1).
\end{equation}
Indeed $\Phi$ is nondecreasing in $m$. At $m=10/13$
use $(e+3/13)/4$ for $e\le9/13$ and $(e-3/13)/2$
thereafter, both at least $e/3$.

For $m\le1/2$ we have
\begin{equation}\label{eq:thirteen}
                        v\ge (13/30)me-o(1).
\end{equation}
This is the short power calculation behind the exponent
$30/13$ in \cite[Section~13]{GM}. We include a verification
in the variable $e$. Put $k=\lfloor1/m\rfloor\ge2$,
$x=km$. Omit terms $o(1)$ for this calculation. As
$(k+1)m\ge1$, the mean value bound for $P^{k+1}$ gives
\[
                 \frac vm\ge \frac{ke}{2(k+1)x}\ge \frac e{3x}.
\]
Use \eqref{eq:Phi} for $P^k$. Its first branch $e/(2x)$
after division by $x$ already suffices. For the other
branch distinguish the following ranges.
\begin{itemize}
\item For $e\ge9/13$, the maximum of $e/(3x)$ and
$(e-1+x)/(2x)$ is at least $e/(3-e)$, by the intersection
at $x=1-e/3$.
\item For $e\le9/13$, if the inner minimum selects the
first term, the maximum of $e/(3x)$ and
$(e-1+8x/5)/(4x)$ is at least $8e/(5(3+e))$.
Otherwise the maximum of $(e+2x/5)/(4x)$ and
$(e-1+x)/(2x)$ is at least $(2+3e)/(10(2-e))$.
\end{itemize}
All three lower bounds in their respective ranges are at
least $13e/30$. For the last one use
$13e^2-17e+6>0$. The numbers $m=5/13$, $e=9/13$
give the critical case already identified in \cite{GM}.

For a factor $P_j$ with $m>1/2$ on $X\le |t|\le\cT$ we
can still use \eqref{eq:thirteen}. It has an ordinary
character coefficient, possibly with a logarithm. On
a dyade of height $H\gg X$, the fourth moment estimate
\cite[(2.9)]{MPPTW} gives
\begin{equation}\label{eq:fourth}
    \int_{|t|\asymp H}|P_j(t)|^4\,\dd t
                    \ll L^{C_B}(H/M_j^2+H^{-3}).
\end{equation}
In detail, for a $1$-separated set $E$ in $[H,2H]$
and an interval $I$ in the dyadic range the quoted
bound is
\[
 \sum_{t\in E}\left|\sum_{l\in I}b_{j,l}l^{-1/2-it}\right|^4
 \ll L^{C_B}\left(H+|E|\big(H^{-2}+M_j^2 H^{-4}\big)\right).
\]
One may take $X^3$ for the base parameter in that
estimate. Conjugate for negative $t$. Average the spaced
sums over a translation of the integers in $[0,1]$.
Partial summation and the integral triangle inequality in
$L^4$ supply the additional $l^{-1/2}$ in our normalization
at a cost $O(M_j^{-1/2})$ in norm. The bound is uniform
in the truncation interval. As $M_j\ll X^2$, the second term is
admissible. Thus $v_j\ge(e-1+2m)/4-o(1)\ge me/2-o(1)$.

\subsect{Small sets of frequencies}
For $E\subset[-\cT,\cT]$ of measure at most $\cT^{1/10}$,
a polynomial $P$ supported on indices of size
$M\ge X^{0.95}$ with sum of squared coefficients after
normalization $\ll M^{-1} L^{O(1)}$ satisfies
\begin{equation}\label{eq:sparse}
                          \int_E |P|^2\ll L^{O(1)}.
\end{equation}
By duality use the kernel
$M^{-1}\sum_{l\asymp M}l^{i(t-t')}$ on $E$, with the
sum over a whole interval containing the indices.
For $|t-t'|\le cM$ and $c$ small the first derivative
test gives $O((1+|t-t'|)^{-1})$. Beyond this, the second
derivative test gives $O(\sqrt{\cT}/M+M^{-1/2})$.
See \cite[Chapter~2]{GK} for the derivative tests.
Both the row and column integrals of the absolute kernel
are $O(L)$. This also proves \eqref{eq:sparse} for $G$.

Consider such an $E$ in $X\le |t|\le\cT$. If some
$M_j$ lies in $[X^\kappa,X^{0.98}]$, where
$0<\kappa<1/(10J)$, the remaining product has length
$\gg X^{1.02-\eta}$. On the chosen factor we have
\[
              \sup_{t\in E}|P_j(t)|\ll_{A'} L^{-A'}
                                   \quad(A'>0).
\]
Use \cite[Lemma~3.9(i),(ii)]{MSTT} and partial
summation. In part (ii) take exponent $\kappa/2$ and
height parameter $M_j^{2/\kappa}$, and increase the
saving to cover the modulus and the number of dyades.
For part (i) one can take height $X^2$ with exponent
$\kappa/2$. Apply \eqref{eq:sparse} to $G$ and the
remaining product. The required coefficient norm follows
from the divisor bound for the number of factorizations
and the elementary moments of the divisor function.

If there is no such factor, one length exceeds $X^{0.98}$.
The second derivative test in the residue classes of its
character gives
\[
   \sup_{X\le |t|\le\cT}|P_j(t)|
            \ll L^{C_B}(\sqrt{\cT}/M_j+X^{-1/2}).
\]
Indeed the phase on a progression of difference $q$
has second derivative of order $|t|q^2/M_j^2$.
This suffices even after multiplication by the measure
of $E$.

\subsect{Completion of the proof of Proposition~\ref{prop:lv}}
On $X\le |t|\le\cT$ split the absolute values of the
factors into dyadic ranges down to $\cT^{-2}$.
Smaller values are negligible by the trivial harmonic
bounds. Of the $O(L^{J+1})$ sets thus formed it remains
to treat those of measure $\cT^e$ with $e>1/10$.
Write the sizes as $\asymp\cT^{-v_i}$, including $G$.
Omit the lengths $M_j<\cT^{\kappa_1}$ in the exponent
calculation, at logarithmic cost, choosing $\eta,\kappa_1$
so small that $s(2-\eta)-J\kappa_1>20/13$. By
\eqref{eq:one-third} and \eqref{eq:thirteen},
\begin{equation}\label{eq:margin}
 v_G+\sum_j v_j\ge
 e\left(\frac13+\frac{13}{30}(s(2-\eta)-J\kappa_1)\right)-o(1)
                          >e+c_{\delta,J}.
\end{equation}
This gives a power saving.

On $L^C\le |t|\le X$ the previous argument with a factor
in $[X^\kappa,X^{0.98}]$ works with the usual mean value
theorem in place of \eqref{eq:sparse}. The uniform bound
now costs a power of $L^{-1}$ as large as desired upon
choosing $C$ sufficiently large in part (i) of the quoted
lemma. Otherwise at most two lengths exceed $X^{0.98}$.
If two do, say $P,R$, use the second derivative test
for both. On $|t|\asymp H$ the integral of the square
of their product is at most a power of $L$ times
\[
             H^3/(PR)^2+H/P^2+H/R^2+1/H .
\]
If just one does, its length exceeds $X^{1.8}$.
The first derivative test in each residue class gives
$O(L^{C_B}/H)$ for that factor since $H\ll X$.
In either case apply Cauchy with the mean square of $G$
on the dyade, which is bounded. Summing proves \eqref{eq:lv}.

\section{Short sums about quadratic values}\label{sec:intervals}

We pass from Proposition~\ref{prop:lv} to the positions
$\cP(n)$. We allow square discriminants here. Write
$\nu=a_1/(2a_2)$, so $z(m)=\sqrt{m/a_2}-\nu$.
The following criterion also allows for arithmetic
weights that we will truncate before applying it.
Throughout this section $N=a_2 X^2$, $0<\eps<1/10$,
$X^{7/10+\eps}\le H\le X$ and $\Delta=H/X$.

\begin{lem}\label{lem:intervals}
Suppose $b(m)$ on $[N/8,12N]$, is bounded by
$L^{C_0}\tau(m)^{C_0}$ and has sum $O_D(NL^{-D})$ on
every subinterval for each fixed $D>0$.
Suppose the same is true of $b'(m)$ with
\begin{equation}\label{eq:bprime}
     \sum_{X<n\le2X}\sum_{|m-\cP(n)|\le 6a_2 H}|b(m)-b'(m)|
                                           \ll_D XH L^{-D}.
\end{equation}
Let $b'$ be a sum of at most $L^{C_0}$ convolutions.
Each has at most $J$ factors with coefficients as for the
$P_j$ in Section~\ref{sec:lv} before division by the index,
and one additional factor $c(d)$ supported on $d\le X^\eta$
with $\sum_d|c(d)|/d\le L^{C_0}$. Interval restrictions
on the individual variables are allowed. Here $J,C_0$
are fixed and $\eta>0$ is sufficiently small depending on
$J,\eps$.

Then for $-\Delta\le u<v\le\Delta$ one has
\begin{equation}\label{eq:shortroot}
  \sum_{X<n\le2X}\left|
          \sum_{n+u\le z(m)<n+v}z'(m)b(m)
                            \right|\ll_A H L^{-A}.
\end{equation}
Also \eqref{eq:cells} holds for $b$.
\end{lem}

\begin{proof}
A bound used for the endpoints is
\begin{equation}\label{eq:small}
        \tau(m)^h\ll_h \sum_{\substack{d\mid m\\d\le m^{1/25}}}
                                                      \tau(d)^{C_h}.
\end{equation}
Remove primes $>m^{1/50}$ with multiplicity. There are
at most $50$ of them. Group the others into products
of size at most $m^{1/25}$ by closing a group as soon
as it reaches $m^{1/50}$. Use a sufficiently large
power of the greatest divisor count of a group.
Consequently any interval of length $J_0\ge X^{1/10}$
in $[N/8,12N]$ has sum of $\tau^h$ at most
$J_0L^{O_h(1)}$. Count multiples of $d$ and use the
harmonic moments of $\tau$, bounded by Euler products.

By \eqref{eq:bprime} we may use $b'$ in
\eqref{eq:shortroot}. Put $\cT=X^{13/10-\eps/2}$
and $Y_1=L^{D_1}$ for $D_1$ sufficiently large after
$A$. Take arbitrary $|\theta_n|\le1$ and in logarithmic
coordinates use the function
\[
  g(w)= e^{w/2}\sum_{X<n\le2X}\theta_n
            \ind_{n+\nu+u\le Xe^{w/2}<n+\nu+v}.
\]
Convolve it with a nonnegative smooth kernel of mass one
supported on $[-r,r]$, $r=\Delta/(XY_1)$, obtained by
dilation of a fixed function. Each boundary interval has
length $O(H/Y_1)$ in $m$. By \eqref{eq:small} their
total cost in \eqref{eq:shortroot} is $O(HL^{C_1}/Y_1)$.
The variation of $e^{w/2}$ off the boundaries costs less.

With the transform $\widehat g(t)=\int g(w)e^{itw}\dd w$,
\[
  \widehat g(t)=2\int_u^v \frac1X
               \sum_n\theta_n ((n+\nu+y)/X)^{2it}\,\dd y .
\]
In each sum take out $((n+\nu)/X)^{2it}$ and apply partial
summation to $(1+y/(n+\nu))^{2it}$. The derivative in $n$ has
modulus $O(|t|\Delta/X^2)$. The transform of the kernel
is $O((1+r|t|)^{-2})$, and
\[
            (1+|t|\Delta/X)(1+r|t|)^{-2}\ll Y_1.
\]
We can therefore bound the smoothed transform by
$O(\Delta Y_1)$ times the sum of $|G(t)|$ and an average
of its absolute partial sums with the same $1/X$
normalization. In this bound $\gamma_{2a_2n+a_1}=\theta_n$ and the other
coefficients vanish, since a common phase
$(2a_2X)^{-2it}$ has modulus one. The
averaging measure on the endpoints is independent of
$t$.

Let $\psi$ be smooth, supported in $(1/2,8)$, and one
on $[3/4,5]$. Write
\[
                  D(t)=\sum_m b'(m)m^{-1-it}\psi(m/N).
\]
Since $e^{w/2}/m=2z'(m)/X$ at $w=\log(m/N)$,
Fourier inversion brings the factor $X/2$ and the
polynomial $D(t)$, up to a phase of modulus one.
The part $|t|>\cT$ is negligible by rapid decay of the
kernel transform, since $r\cT\ge X^{\eps/2}/Y_1$.
It suffices to show
\begin{equation}\label{eq:GD}
          \int_{|t|\le\cT}|G(t)D(t)|\,\dd t\ll_F L^{-F}
\end{equation}
for every fixed $F>0$ and all the allowed coefficients.
We will absorb the factor $X\Delta Y_1=HY_1$ by choosing
$F$ at the end.

For $|t|\le 2L^C$ with $C$ sufficiently large after $F$,
use partial summation and the long sum hypothesis on $b'$.
On the rest, fix $d$ in each convolution and split the
other variables into dyadic ranges. Retain the boxes
meeting the support of $\psi$. Their lengths have product
$\asymp N/d$. Separate $\psi$ by Fourier inversion in
the logarithm of the product. For a transform variable
$z$ of modulus at most $\cT$, translate the integration
variable to remove the common shift in the polynomials.
This only multiplies the coefficients of $G$ by constants
of modulus one. For the new frequency of modulus at least
$L^C$, apply Proposition~\ref{prop:lv} with $\delta=\eps/3$,
since $2\cT<X^{13/10-\eps/3}$ for large $X$.
For a smaller frequency we have $|z|\ge L^C$ and an
interval of length $O(L^C)$, so rapid transform decay
absorbs the trivial bounds. For $|z|>\cT$ this decay
works on the whole interval. The dyadic ranges and
the harmonic sums of the corrections cost only powers
of $L$. This proves \eqref{eq:GD}, and hence
\eqref{eq:shortroot}.

For the maximum in \eqref{eq:cells}, first replace
$z'(m)$ by $1/(2a_2n+a_1)$ in each cell. The relative
error is $O(H/X^2)$ and \eqref{eq:small} suffices.
Divide $[X,2X]$ into $O(L^E)$ blocks of length
$O(XL^{-E})$ and $[-H,H]$ into $O(L^E)$ intervals of
length $O(HL^{-E})$. For a shift $h$ at a division point
and an index block centered at $n_0$, fix the corresponding
position at $z(\cP(n_0)+h)-n_0$. This lies in
$[-\Delta,\Delta]$ for large $X$, since it equals
\[
  \frac{h-\mathfrak d/(4a_2)}
       {a_2\big(\sqrt{(\cP(n_0)+h)/a_2}+n_0+\nu\big)} .
\]
Its derivative in $n_0$ is $O_{\cP}(H/X^2)$, so the change
in position within the block is $O_{\cP}(\Delta L^{-E})$. Rounding either
endpoint of an arbitrary interval to the mesh costs the
same order. By \eqref{eq:small} these boundary changes
cost $O(XH L^{C_2-E})$ in all, even if the two endpoints
are chosen separately for every $n$. Sum the estimates
\eqref{eq:shortroot} over blocks and pairs of mesh points,
increasing the precision after fixing $E$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cells}]
For $\mu\xi$ and $\Lambda\xi-\delta_\xi$ the long sum
bounds are Siegel--Walfisz estimates. To see the required
convolutions use the following form of the Heath-Brown
identity \cite{HBid}. With $M_\xi(s)$ the Dirichlet series
of $\mu\xi$ cut at $(16N)^{1/4}$, take
\begin{equation}\label{eq:HB}
        \sum_{j=1}^4 (-1)^{j-1}\binom4j
                   M_\xi(s)^j L(s,\xi)^{j-1}.
\end{equation}
This agrees with $1/L(s,\xi)$ through index $16N$ since
$(1-M_\xi(s)L(s,\xi))^4$ has no nonzero coefficient in
that range. For $\Lambda\xi$ convolve with $\xi\log$.
Take $b'=b$ in both cases. Finally,
$\lambda\xi=(\mu\xi)*(\ind_{\rm squares}\xi)$.
Truncate the squares $d=j^2$ at $X^\eta$. The long
sum error is $O(N X^{-\eta/2})$, and the truncated
sum has the required cancellation by Siegel--Walfisz.
For $X^\eta<j^2\le X^{0.66}$ there are $O(H/j^2)$
multiples per cell. For larger $j^2$ the total count,
including multiplicity, is $O(X^{2-0.33})$, since the
cells have bounded overlap. This proves \eqref{eq:bprime}.
Apply Lemma~\ref{lem:intervals}.
\end{proof}

\section{Restricting to the cells in a given class}\label{sec:windows}

Fix $0<\eps<1/10$ and take $H=X^{7/10+\eps}$,
$\Delta=H/X$. Keep the notation of Section~\ref{sec:classes}.
Set
\[
 w_-=\min(0,\sigma\Delta),\qquad w_+=\max(0,\sigma\Delta),
                 \qquad J_n=[n+w_-,n+w_+).
\]
Thus we use the right side for negative discriminant and
the left for positive discriminant. This choice will
simplify the treatment of the exceptional indices in
Section~\ref{sec:selection}. Put
\[
  p_{r,m}=\frac{A_r(m)}{\Delta}
                  \ind_{\{(z(m)-r-w_-)/Q\}<\Delta/Q},
\]
where $\{t\}$ denotes the fractional part of $t$. Equivalently
we select the cells $z(m)\in J_n$ with $n\equiv r\bmod Q$.
We use two estimates of different kinds. The first takes absolute
values separately for each $n$. The second allows divisor
coefficients that can be chosen freely for the whole sum.

\begin{prop}\label{prop:windows}
We have
\begin{equation}\label{eq:mass}
 \sum_{\substack{X<n\le2X\\n\equiv r\bmod Q}}
       \left|\sum_{z(m)\in J_n}p_{r,m}-1\right|
                                          \ll_{\eps,A} X L^{-A}.
\end{equation}
Let $I\subset[X-1,2X+1]$ be an interval. Let $S(m)$
be one of $1,f(m),O_f(m,u)$ with $0\le 2u\le T$,
or
\begin{equation}\label{eq:test}
               \sum_{\substack{abc=m\\a,c\le X^{1.01}}}
                         \alpha_a\beta_c D(a,c,m)
\end{equation}
with the coefficients and comparisons of Theorem~\ref{th:sequence}.
Then
\begin{equation}\label{eq:periodic}
 \sum_{z(m)\in I}p_{r,m}S(m)=
        \frac1Q\sum_{z(m)\in I}A_r(m)S(m)+
                             O_{\eps,A,h,j}(X L^{-A}).
\end{equation}
\end{prop}

\subsect{Truncating the corrections inside short intervals}
For the mass we will use $A_r(m)/z'(m)-1$.
For \eqref{eq:periodic} we need $A_r(m)S(m)/z'(m)$.
The overlap is a case of \eqref{eq:test}, since
$a,c<\sqrt m\,e^u$ on its support. We describe both
expansions to specify where coefficient bounds are used.

For a single variable use Section~\ref{sec:classes}, with
or without $f(m)$. For \eqref{eq:test} consider the series
in $a,c,b$ of $W_r(acb)$, with or without
$\lambda(acb)F(acb)$. Initially omit $\alpha_a,\beta_c$
and all the comparisons. Keep the marks as measures until
after extracting coefficients. For a character $\xi$ in
the expansion of the class condition, extract $R_\xi$ in
each variable in the first case and $U_\xi$ in each variable
in the second case. Thus, if the correction indices are
$d_1,d_2,d_3$, put
\[
             a=d_1a',\qquad c=d_2c',\qquad b=d_3b'.
\]
It is now that we insert $\alpha_{d_1a'}$, $\beta_{d_2c'}$
and the restrictions on $a,c,m$. In particular the two
arbitrary coefficients need no multiplicative property.

Let $d$ be the product of the correction indices. Their
norms summed over the decompositions of $d$ are bounded
by $L^{C_1}g_*(d)$ with $g_*$ multiplicative and
\begin{equation}\label{eq:gstar}
 \begin{split}
   g_*(p)&=C_2(p^{-1}+\ind_{p\mid Q}+h_p),\qquad
   g_*(p^i)=(i+1)^{C_2}\quad(i\ge2),\\
   \sum_d \frac{g_*(d)^2}{d^{1-1/V}}&\ll L^{C_3}.
 \end{split}
\end{equation}
Indeed, away from $Q$ the linear coefficients after
extraction are $O(1/p+h_p)$, and for degree $i\ge2$
there are polynomially many terms, each of polynomial
size in $i$. At the primes of $Q$ first use
$d_0\pi_r(d_0)\le Q\rho(d_0)$ for the original part
$d_0$ on these primes, ignoring the phase at $b_{d_0}$.
The inverse local factors from extraction have coefficients
of polynomial growth as well. This gives the pointwise
bound including the case of zero constant terms at some
primes. For the last bound use the Euler product,
$p^{1/V}\le e$ on the marks, and $\sum_p h_p/p\ll\ell$.
The bound holds also with an extra $\tau(d)^k$ in the
numerator for any fixed $k$, changing $C_3$.

Fix $0<\eta\le1/100$. We can omit $d>X^\eta$ at a cost
of $O_A(XH L^{-A})$ in absolute sum on
\[
   \cC=\bigcup_{X-1\le n\le2X+1}[\cP(n)-6a_2 H,\cP(n)+6a_2 H],
\]
where the union is over integers. This is before division
by $1/z'(m)$ or by $\Delta$. The cost on $[N/8,12N]$
is $O_A(N L^{-A})$. To see this, the omitted terms at $m$
are bounded by
\[
     L^{C_4}\tau(m)^{C_4}
              \sum_{\substack{d\mid m\\d>X^\eta}}g_*(d).
\]
This pointwise majorant with the condition $d>X^\eta$
deleted also bounds the truncated sums. It is
$O(L^{C_5}\tau(m)^{C_5})$ by \eqref{eq:gstar}.
On the full interval Cauchy's inequality, divisor moments
and \eqref{eq:gstar} suffice. In $\cC$, first consider
$d$ with a prime power $p^i\Vert d$ above $X^{0.66}$.
For $i=1$ the gain $O(X^{-0.66})$ in $g_*(p)$ suffices
since $e^V=X^{o(1)}$. For $i\ge2$ the number of $m$ to
consider is at most
\[
        12N\!\!\sum_{\substack{p^i>X^{0.66}\\2\le i\ll L}}
                                        p^{-i}
                              \ll X^{2-0.33+o(1)}.
\]
Use the pointwise bound $X^{o(1)}$ on all the weights.

In every other $d$, group whole prime powers until their
product $d'$ first exceeds $X^\eta$. Then $d'\le X^{0.67}$
and $g_*(d)\le g_*(d')\tau(m)^{C_5}$. By Cauchy's
inequality and the divisor moments from \eqref{eq:small}
it suffices to bound
\[
 \sum_{m\in\cC}\sum_{\substack{d'\mid m\\X^\eta<d'\le X^{0.67}}}
                 g_*(d')^2
  \ll XH\sum_{d'>X^\eta}\frac{g_*(d')^2}{d'}
  \ll XH L^{C_3}\exp(-\eta L/V).
\]
The first bound uses $d'\le H$ in each interval. Since
$L/V=\ell^5$, the cost is admissible.

\subsect{Mass}
For $b(m)=A_r(m)/z'(m)-1$ the long sum hypothesis
of Lemma~\ref{lem:intervals} follows from
\eqref{eq:classdiv} at $k=1$ by partial summation.
Keep $d\le X^\eta$ as above for $b'$. For each term
$R_\xi$ use its two character factors, and for $U_\xi$
apply \eqref{eq:HB} to each of the two M\"obius factors.
There are at most fourteen factors, all of the required
form. The harmonic norm of the additional factor is
bounded by a power of $L$, by \eqref{eq:gstar} and
Cauchy's inequality. Take $\eta$ sufficiently small for
the lemma. Apply \eqref{eq:shortroot} with $u=w_-$ and
$v=w_+$. On every such cell the sum of $z'(m)$
is $\Delta+O(1/X)$ by integration. Dividing by $\Delta$
and restricting the indices proves \eqref{eq:mass}.

\subsect{Selecting the class}
The indicator in $p_{r,m}$ selects an interval of
length $\Delta/Q$ on the circle in the variable $z(m)/Q$.
Use the truncated corrections in both sums of
\eqref{eq:periodic}. Convolve the indicator with a smooth
kernel of mass one and radius $X^{-0.305}$ on the circle.
The boundary strips contain $O(X^{2-0.305}+X)$ integers
$m$ in all, by counting the periods. This costs a power
saving after division by $X\Delta$, even using the pointwise
bound $X^{o(1)}$ on the unnormalized coefficients.
Truncate the Fourier series at $X^{0.31}$ by rapid decay
of the transform. Each coefficient after division by
$\Delta$ is $O(1)$ and the constant term is $1/Q$.

For a nonzero frequency the phase is $e(\gamma\sqrt m)$
up to a constant of modulus one, with $L^{-3}\ll_{\cP}|\gamma|\le X^{0.31}$. Put $F_0=|\gamma|X$.
Remove $z'(m)$ by partial summation. Fix the correction
indices. For \eqref{eq:test} leave the two factors $a',c'$
intact and expand the remaining $R_\xi$ or $U_\xi$ in $b'$
as for \eqref{eq:mass}. For a one-variable test expand its
only factor this way. Split all variables into dyadic
ranges. Their lengths have product $\asymp N/d$ on the
boxes to consider.

Suppose first that the variables can be put in two groups
with products of lengths $P,R\ge X^{0.64}$. Separate
every comparison, including the endpoints of $I$, at a
cost $O(L)$ each. Indeed, divide the monomials to put
the first group on the left and the second on the right.
Assign joint ranks to the possible values, giving equal
values equal rank. Detect the sign of the difference by
Fourier expansion on a cyclic group of more than twice
the number of ranks and at most four times that number.
The sum of absolute Fourier coefficients of an interval
is logarithmic in this number, by the geometric series.
There are $X^{O(1)}$ tuples. This works also for strict
inequalities and equalities.

Group the coefficients on each side by product. The
resulting sums are of the form
\[
        \sum_{i\asymp P,\,j\asymp R} A_i B_j
                                     e(\gamma\sqrt{dij}).
\]
The two Euclidean norms are bounded by $\sqrt P$ and
$\sqrt R$ up to powers of $L$ and $\tau(d)$, since the
number of factorizations is divisor-bounded. Up to such
powers the sum is
\begin{equation}\label{eq:phase}
    \ll PR\left(\frac1{F_0}+\frac1P+\frac1R+
                              \frac{F_0}{PR}\right)^{1/2}.
\end{equation}
To verify this insert a smooth cutoff in $dij/N$, one
on the entire box, with fixed compact support in
$(0,\infty)$. Multiplied by the phase, its Fourier
transform in the logarithmic variable is $O(F_0^{-1/2})$
for $|t|\ll F_0$ by the second derivative test. Beyond
a sufficiently large multiple of $F_0$ the transform
is $O_D(|t|^{-D})$ by integration by parts. Fourier
inversion, Cauchy's inequality and the mean value theorem
for Dirichlet polynomials therefore give the bound
$F_0^{-1/2}\sqrt{(F_0+P)P(F_0+R)R}$, as claimed.
Here $F_0/(PR)\ll X^{-0.68}$, so we gain $X^{-0.32}$.

If all lengths are below $X^{0.64}$, we can form a group
with product between $X^{0.64}$ and $X^{1.28}$ and use
the complement. Thus if the partition fails, one length
$P$ is $\gg X^{1.35}$. It must belong to an ordinary
character, since $a',c'\le X^{1.01}$ in the three-variable
case and the M\"obius variables have size $O(X^{1/2})$.
Fix the other variables and keep the comparisons as
intervals. Split into progressions for the long character.
The second derivative test for sums \cite[Chapter~2]{GK}
gives, relative to $P$ and up to logarithmic factors,
\[
                     \ll F_0^{1/2}/P+F_0^{-1/2}.
\]
This suffices as well. Sum the remaining variables
absolutely. The dyadic decompositions and the sum over
corrections with weight $1/d$ cost only powers of $L$.
The gain $X^{-0.32}$ absorbs the number of frequencies.
This proves \eqref{eq:periodic}.

\section{Choosing one integer near each quadratic value}\label{sec:selection}

\begin{proof}[Proof of Theorem~\ref{th:sequence}]
Take a block $X<n\le2X$ with $X$ a power of two. Use
Section~\ref{sec:windows} for fixed $0<\eps<1/10$ with
\[
           Q=\operatorname{lcm}\{d\in\NN:d\le\ell\}.
\]
Then $D_*q_\chi\mid Q$ for large $X$ and $Q\le L^2$ by the
prime number theorem. For $s=n\bmod Q$ start with
$p_{s,m}$ on $z(m)\in J_n$. These numbers
are nonnegative by \eqref{eq:expect}. For every fixed $k$
we have
\begin{equation}\label{eq:moments}
       \sum_n\sum_{z(m)\in J_n}
             p_{n\bmod Q,m}\tau(m)^k\ll_k L^{C_k}X
\end{equation}
by the pointwise bound on $W_s$ and \eqref{eq:small}.

\subsect{Discarded choices}
Keep only
\begin{equation}\label{eq:keep}
 \sigma(m-\cP(n))>0,\qquad \tau(m)\le\exp(\ell^{3/2}),\qquad
                   d^2\nmid m\ \text{for every }d^2\ge X/2 .
\end{equation}
The total cost in \eqref{eq:moments} is $O_{k,A}(XL^{-A})$
for every fixed $A$. By \eqref{eq:z} only $O_{\cP}(1)$ integers per cell can
fail the first condition, with individual cost $X^{o(1)}/H$.
Use \eqref{eq:moments} with $k+1$ for the second.
For the third there are
$O(X^2\sum_{d\ge\sqrt{X/2}}d^{-2})=O(X^{3/2})$
integers to consider in the whole range, each again
costing at most $X^{o(1)}/H$.

Let $Z_n$ be the mass left in cell $n$. Summing
\eqref{eq:mass} over $s$ gives
\begin{equation}\label{eq:zsum}
                   \sum_n|Z_n-1|\ll_{\eps,A} X L^{-A}.
\end{equation}
When $Z_n\ge1/2$ choose $m_n$ independently with
probabilities $p_{s,m}/Z_n$ on the retained choices.
The discussion
after \eqref{eq:classweight} supplies both congruences
modulo $Q$ and the root $t_n$ of $\cP$ modulo $m_n$.

\subsect{Cells of small mass}
For each $n$ with $Z_n<1/2$ we make a deterministic
choice satisfying both congruences and the root condition
with $\tau(m_n)\le L^{C_0}$ for a fixed $C_0$. Write
$x_n=2a_2 n+a_1$. For
\[
  1<s\le X^{1/4},\qquad s\equiv1\bmod 2a_2 Q,\qquad
           (s,x_n)=1,\qquad v=n-\frac{a_1(s-1)}{2a_2},
\]
consider the homogeneous quadratic
\begin{equation}\label{eq:fallback}
      m=a_2v^2+a_1vs+a_0s^2
              =\cP(n)-\frac{\mathfrak d}{4a_2}(s^2-1).
\end{equation}
This explains our choice of side. The value is in the
cell $z(m)\in J_n$ and satisfies $\sigma(m-\cP(n))>0$
since $4a_2m=x_n^2-\mathfrak d s^2$, $s^2\le X^{1/2}$
and $\mathfrak d\ne0$. Also $v\equiv n\bmod Q$ so
$m\equiv\cP(n)\bmod Q$. Since $(s,mQ)=1$ we may take
$t_n\equiv v s^{-1}\bmod mQ$.

There are $\gg_{\cP} X^{1/4}/(Q\log(2X))$ possible $s$,
by inclusion-exclusion with error $O(\tau(x_n))$.
For the sum of $\tau(m)$ use \eqref{eq:small}.
If $d\mid m$, then
$\mathfrak d s^2\equiv x_n^2\bmod d$, which allows
$O_{\cP}(\tau(d))$ classes of admissible $s$ modulo $d$.
Indeed $s$ is a unit at every prime of $d$, so there are
at most two classes at each good prime power. At a bad
prime $p$ and exponent above $v_p(\mathfrak d)$, first
divide by $p^{v_p(\mathfrak d)}$ and solve for the square
of a unit. The number of lifts is bounded in terms of
$\cP$ alone, as are the counts at all lower exponents.
Consequently
\[
       \sum_s \tau(m)
       \ll \sum_{d\ll X^{2/25}}\tau(d)^{C_1}(1+X^{1/4}/d)
       \ll X^{1/4}L^{C_2}.
\]
A suitable choice follows. The last condition in
\eqref{eq:keep} is dispensable for these cells.

For $\cP(t)=t^2+1$, every selected value, random or
deterministic, divides a sum $t_n^2+1$. Its odd primes
are $1\bmod4$, and $4\nmid m_n$. In the Gaussian integers
use only one of the conjugate factors of each odd prime,
with its full multiplicity, and at most one factor $1+i$.
The resulting integer is divisible by no rational prime
and has norm $m_n$. This gives the primitive representation.

\subsect{Expected values}
Consider the tests $S$ of Proposition~\ref{prop:windows}.
Each is bounded by a fixed power of $\tau$ depending only
on $h$. For $Z_n\ge1/2$, on the retained set we have
\[
  \sum_m p_{s,m}|1/Z_n-1|^2
             =(Z_n-1)^2/Z_n\le 2|Z_n-1|.
\]
Thus Cauchy's inequality, \eqref{eq:moments} and
\eqref{eq:zsum} give a total cost $O_{\eps,A,h}(XL^{-A})$
for the normalization. For $Z_n<1/2$ the number of cells
and their total retained mass are $O_{\eps,A}(XL^{-A})$.
Use \eqref{eq:moments} and Cauchy's inequality for this
mass, and $\tau(m_n)\le L^{C_0}$ for the new choices.
We can therefore compute the expectations using the
original weights.

In the block take the larger ranges
\begin{equation}\label{eq:enlarged}
            a,c\le Xe^{-\ell^2},\qquad ac\le Ne^{-W/2},
                    \qquad 0\le 2u\le T
\end{equation}
for the two tests. For any interval of indices $I$ in
the block, the selected cells are obtained by using in
\eqref{eq:periodic} an interval whose endpoints differ
from those of $I$ by at most one. For each fixed $a,c$,
the comparisons in $m$ specify an interval. Apply
\eqref{eq:periodic} and then \eqref{eq:classdiv}. The
sum of the absolute coefficient bounds at $ac=k$ is at
most $\tau(k)^{2h+1}$. This gives, for each class $s$
modulo $Q$, the reference sum
\[
  \sum_{a,c}\alpha_a\beta_c\frac{g_{Q,s}(ac)}Q
                        \int_I D(a,c,\cP(t))\dd t ,
\]
with $a,c$ restricted as desired in \eqref{eq:enlarged}.
Indeed $m$ at $z(m)=t$ is $\cP(t)+\mathfrak d/(4a_2)$.
Changing this argument to $\cP(t)$ changes the interval
in $t$ by $O_{\cP}(1/X)$ at each end, by monotonicity
and $\cP'(t)\asymp X$. We used $\sum_{k\le N}\tau(k)^{2h+1}g_{Q,s}(k)\ll L^{C_h'}$
to absorb bounded endpoint changes. This follows from
$g_{Q,s}(k)\le Q\rho(k)/k$.

For $q\mid Q$ average over $s\equiv r\bmod q$.
The mean of $g_{Q,s}(k)$ over these classes is $g_{q,r}(k)$
by counting on a common period. The same relation for
$d_{f,Q,s}$ follows by first using finitely many primes
and then taking the limit. Replacing the integral divided
by $q$ by the count on this class costs $O(1)$ at each
$a,c$, before multiplying by the densities and coefficients.
We obtain \eqref{eq:two} in expectation throughout the
larger ranges. By \eqref{eq:classover} and
\eqref{eq:classsign} the same holds for \eqref{eq:ov}
and
\begin{equation}\label{eq:beforelimit}
  \sum_{n\in\cI} f(m_n)
     =\theta d_{f,q,r}\frac{|I|}{q}\Poi(M)B+
                                        O_{\eps,A}(XL^{-A}).
\end{equation}

\subsect{Simultaneous choices}
Fix $A,h,j$. Every variable in one of these sums has
modulus at most $\exp(C_h\ell^{3/2})$. Hoeffding's
inequality \cite[Theorem~2]{Hoeff} applied to the real
and imaginary parts shows that a deviation above $XL^{-A}$
has probability at most
\[
             4\exp\big(-c X L^{-2A}\exp(-C_h'\ell^{3/2})\big).
\]
For the coefficients it suffices to use real signs times
the stated bounds, by convexity separately in each
coefficient, losing at most a factor four for complex
coefficients. The number of choices is at most
$\exp(O(X e^{-\ell^2}))$. All intervals, classes and
overlap thresholds give just $X^{O(1)}$ possibilities
on the finite sample space of individual tuples. One
monomial comparison has $X^{O(1)}$ traces as well.
After taking logarithms its outcomes are signs of
$X^{O(1)}$ linear forms in four real parameters.
An arrangement of $s$ hyperplanes in fixed dimension
has polynomially many faces of all dimensions. This
follows by adding the planes one at a time and counting
the subdivisions on each new plane by induction on the
dimension. Thus equalities are covered too.

Since $\ell^2$ dominates $C_h'\ell^{3/2}+2A\ell$,
the sum of the failure probabilities tends to zero.
We can realize all the asserted estimates at once,
keeping \eqref{eq:beforelimit} for the moment.

\subsect{A single sequence}
At stage $b\ge1$ use $\eps=1/(20+b)$ and require errors
at most $XL^{-b}$ for integer $h,j\le b$, using extra
precision in the preceding proof. Take increasing dyadic
thresholds beyond which each finite list is feasible.
Use the greatest stage reached in each block. This
gives the distance and congruences in \eqref{eq:distance},
and strict increase follows from the disjoint cells.
For the initial terms take $m_n=n$, or $m_n=n^2+1$
in the special case $\cP(t)=t^2+1$.

Any real scale $X$ needs at most two dyadic blocks apart
from a possible endpoint. A single term costs $X^{o(1)}$.
The margins in \eqref{eq:Y} and in $u\le L/\ell^{10}$
place the required ranges inside \eqref{eq:enlarged}
of each block for large $X$. Imposing the three smaller
cutoffs there uses at most three more comparisons. Every $q\le\ell/2$ divides
both corresponding moduli $Q$. Finally
$\Poi(M)B\to1$ by \eqref{eq:expect}. This proves all
the assertions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:corner}]
The large square correction following \eqref{eq:split}
is absent on all the choices satisfying \eqref{eq:keep},
since $\sqrt{m_n}>X/2$ on the dyadic block of scale $X$. It costs $O_A(XL^{-A})$ on the
remaining indices by \eqref{eq:zsum} and the divisor
bound there, using the same successive stages.
For $u\ge3\ell^2$ we have $R_{m_n}(u)\le Y$.
By \eqref{eq:two} the part with $ac\le Z$ and both
variables below the threshold is negligible provided
that, for $n\in[X,2X]$,
\begin{equation}\label{eq:reference}
       \sum_{\substack{a,c\le \sqrt{\cP(n)}\,e^{-u}\\ ac\le Z}}
                      f(a)\mu(c)g_{q,r}(ac)\ll_A L^{-A}.
\end{equation}

For this last estimate write $k g_{q,r}(k)=\rho_{q,r}(k)$.
It is multiplicative, equal to $\rho(k)$ away from the
primes of $q$ and bounded at $p^i$ by $p^{v_p(q)}\rho(p^i)$.
In the two-variable series of
$f(a)\mu(c)\rho_{q,r}(ac)$ extract $U_0$ in both
variables. The remaining series has absolute norm at
$(3/4,3/4)$ bounded by $q^{O(1)}$. Indeed the linear
terms cancel at good primes away from $q$. The local
bounds at the remaining primes cost at most
$C_{\cP} p^{v_p(q)}$ each. Truncate the
product of the two correction indices at $X^{1/10}$.
In the sum with harmonic weights the tail costs
$O(q^{O(1)}L^{C} X^{-1/40})$.

The square $a,c\le X^{1/3}$ is contained in the range
of \eqref{eq:reference}. For each retained correction
the sum in either remaining variable there is
$O_A(L^{-A})$ since $\sum_{j\ge1}U_0(j)/j=0$ with
a tail bound from \eqref{eq:sums}. Outside this square
split at $a=X^{1/3}$, summing in $a$ if $a>X^{1/3}$
and otherwise in $c>X^{1/3}$. With the other index
fixed the long variable runs through an interval with
lower endpoint at least $X^{1/3-1/10}$, so the same
estimate applies. This proves \eqref{eq:reference}.
Using \eqref{eq:bias} and \eqref{eq:ov} in the exact
identity gives \eqref{eq:corner}.
\end{proof}

\subsect{Assistance and verification}
The accompanying file \texttt{NearSquares.lean} checks finite
identities used in the argument. The script
\texttt{nearsquares\_checks.py} tests finite examples. These
checks do not establish the analytic estimates or the external
inputs.

OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, bibliography, code and
internal reviews. The proofs are proposed arguments.
No part is claimed to have been verified and understood by a human.

\clearpage
\begingroup
\fontsize{10.35pt}{12.6pt}\selectfont

\endgroup

\end{document}